\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{linkblue}{RGB}{24,65,112}
\hypersetup{colorlinks=true,linkcolor=linkblue,citecolor=linkblue,
 urlcolor=linkblue,
 pdftitle={Bombieri--Stepanov via the e\~ne product},
 pdfauthor={Antoine-Auguste Le Blanc},
 pdfsubject={Riemann Hypothesis for curves, auxiliary functions, Galois averaging, and the ene product}}
\newcommand{\FF}{\mathbb F}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\ene}{\star}
\DeclareMathOperator{\Fix}{Fix}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\Gal}{Gal}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]

\title[Bombieri--Stepanov via the e\~ne product]{Bombieri--Stepanov via the e\~ne product}
\author{Antoine-Auguste Le Blanc}
\email{leblanc.antoine.auguste@gmail.com}
\thanks{Cryptographic Author ID: \texttt{b604812530b3535b23d6dbb0f5abe32d1ed1a9de35fb4f7d04d62cff08ea19c8}.}
\date{27 December 2026}

\begin{document}
\begin{abstract}
We simplify the Bombieri--Stepanov proof of the Riemann Hypothesis for
algebraic curves over finite fields using the e\~ne product. The auxiliary
function is constructed by an e\~ne power, which amplifies the
multiplicities of its zeros. Exact Galois averaging, including ramified
fibers, yields a two-sided point bound. The conjugate e\~ne square then
determines the moduli of the reciprocal roots of the zeta function.
The proof requires neither the functional equation nor \'etale cohomology.
\end{abstract}
\maketitle

\section{Statement and notation}

The conjecture originated in Artin's work on quadratic function fields;
Hasse proved the genus-one case, and Weil proved the result for arbitrary
genus \cite{OortSchappacher}.

Let $C/\FF_q$ be a smooth projective geometrically connected curve of
genus $g$, and put $N_n=\#C(\FF_{q^n})$. The classical zeta-function
formulas are
\begin{equation}\label{eq:zeta}
 Z_C(t)=\exp\left(\sum_{n\ge1}\frac{N_n}{n}t^n\right)
 =\frac{P_C(t)}{(1-t)(1-qt)},\qquad
 P_C(t)=\prod_{i=1}^{2g}(1-\alpha_i t)\in\ZZ[t],
\end{equation}
with
\begin{equation}\label{eq:classical}
 P_C(0)=1,\qquad \prod_{i=1}^{2g}\alpha_i=q^g,\qquad
 \sum_{i=1}^{2g}\alpha_i^n=q^n+1-N_n.
\end{equation}
For $C_e=C\otimes_{\FF_q}\FF_{q^e}$ one has
\begin{equation}\label{eq:basechange}
 P_{C_e}(t)=\prod_{i=1}^{2g}(1-\alpha_i^e t).
\end{equation}
These facts precede the Riemann Hypothesis; see
\cite[\S5.1, Theorem~5.1.15 and Corollary~5.1.16]{Stichtenoth}.
Riemann--Roch, divisors, and finite extensions of function fields are
used in the form given in \cite[Chapters~1 and~3]{Stichtenoth}.

\begin{theorem}\label{thm:main}
Every reciprocal root in \eqref{eq:zeta} satisfies $|\alpha_i|=\sqrt q$.
Consequently, for every $n\ge1$,
\[
 \bigl|\#C(\FF_{q^n})-q^n-1\bigr|\le 2gq^{n/2}.
\]
\end{theorem}

We use Bombieri's auxiliary-function argument
\cite[Sections~II--III]{Bombieri}. For polynomials with constant term
$1$, the \emph{P\'erez-Marco e\~ne product} is
\begin{equation}\label{eq:ene}
 \left(\prod_i(1-a_iT)\right)\ene
 \left(\prod_j(1-b_jT)\right)=\prod_{i,j}(1-a_ib_jT).
\end{equation}
This operation is defined over the coefficient field by universal
integer polynomials \cite[\S2]{PerezMarco}. Its ghost components are
\begin{equation}\label{eq:ghosts}
 -\frac{TP'(T)}{P(T)}=\sum_{n\ge1}w_n(P)T^n,
 \qquad w_n(P)=\sum_i a_i^n,
\end{equation}
so that
\begin{equation}\label{eq:operations}
 w_n(P\ene Q)=w_n(P)w_n(Q),\qquad
 (1-aT)^{\ene m}=1-a^mT.
\end{equation}
Inversion identifies the e\~ne product with the multiplication of the big Witt ring
\cite[Theorem~14]{BarskyPerezMarcoRamis}; the rational subring is the
characteristic-polynomial ring of endomorphisms \cite{Almkvist}.

\section{The auxiliary function}

\begin{lemma}\label{lem:auxiliary}
Let $k=\overline{\FF}_p$, let $X/k$ be a smooth projective connected
curve of genus $h$, and set $K=k(X)$. Suppose that $s$ is a power of
$p$, $Q=s^2$, and $s>(h+1)^2$. If a purely inseparable $k$-morphism
$\psi:X\to X$ has degree $Q$ and satisfies $\psi^*K\subseteq K^Q$, then
\begin{equation}\label{eq:twisted-upper}
 \#\Fix(\psi)\le Q+(2h+1)\sqrt Q.
\end{equation}
\end{lemma}

\begin{proof}
If $\psi$ has no fixed point, the conclusion is immediate. Otherwise
choose a fixed point $P$. Pure inseparability gives $\psi^*P=QP$.
Write $R_a=L(aP)$ and $r_a=\dim_k R_a$, and set
\[
 \ell=s-1,\qquad m=s+2h.
\]
Choose bases $f_i$ of $R_\ell$ and $h_j$ of $R_m$ whose pole orders
$a_i$ and $b_j$ at $P$ are distinct within each basis. Such bases exist
because $\dim_k L(aP)/L((a-1)P)\le1$. Riemann--Roch gives
\begin{align*}
 r_\ell r_m-r_{s\ell+m}
 &\ge (s-h)(s+h+1)-(s^2+h+1)\\
 &=s-(h+1)^2>0.
\end{align*}
The functions $f_i^s h_j$ therefore satisfy a relation
\begin{equation}\label{eq:relation}
 \sum_{i,j}c_{ij}f_i^s h_j=0,\qquad (c_{ij})\ne0.
\end{equation}
Define
\begin{equation}\label{eq:seed}
 U=\sum_{i,j}c_{ij}^{1/s}f_i(\psi^*h_j)^{1/s}.
\end{equation}
The roots exist in $K$ because $k$ is perfect and
$\psi^*K\subseteq K^{s^2}$. The nonzero summands have pole orders
$a_i+s b_j$. These are pairwise distinct: equality for two pairs would
give $a_i-a_{i'}=s(b_{j'}-b_j)$, while $0\le a_i,a_{i'}<s$.
Thus
\begin{equation}\label{eq:seed-poles}
 U\ne0,\qquad U\in L((\ell+sm)P).
\end{equation}

Construct the auxiliary function by the e\~ne power
\begin{equation}\label{eq:aux-power}
 1-FT=(1-UT)^{\ene s},\qquad
 F=U^s=\sum_{i,j}c_{ij}f_i^s\psi^*h_j.
\end{equation}
If $x\ne P$ is fixed by $\psi$, evaluation of
\eqref{eq:relation} gives $F(x)=0$. Since $F=U^s$, its order of
vanishing at $x$ is at least $s$. By \eqref{eq:seed-poles},
\[
 s\bigl(\#\Fix(\psi)-1\bigr)
 \le \deg(F)_0=\deg(F)_\infty\le s(\ell+sm).
\]
Hence $\#\Fix(\psi)\le1+\ell+sm=s^2+(2h+1)s$.
\end{proof}

For $X/\FF_Q$, let $\Frob_Q$ denote the $Q$-power Frobenius
endomorphism, base changed to $k$. It is a $k$-morphism of degree $Q$
with pullback image $K^Q$. For every geometric automorphism $\sigma$,
the morphism $\sigma^{-1}\Frob_Q$ has the same properties. When
$Q=s^2$ and $s>(h+1)^2$, Lemma~\ref{lem:auxiliary} gives
\begin{equation}\label{eq:twisted-count}
 T_\sigma(Q)=\#\{x\in X(k):\Frob_Q(x)=\sigma x\}
 \le Q+(2h+1)\sqrt Q.
\end{equation}

\section{Exact Galois averaging}

\begin{lemma}\label{lem:average}
Let a finite group $G$ act on a set $Y$, and let $F:Y\to Y$ commute
with $G$. Write $\overline F$ for the induced map on $Y/G$. If the
fixed-point sets in question are finite, then
\begin{equation}\label{eq:average}
 \sum_{\sigma\in G}\#\{y\in Y:F(y)=\sigma y\}
 =|G|\,\#\Fix(\overline F).
\end{equation}
\end{lemma}

\begin{proof}
An orbit contributes only if $F$ preserves it. For each point $y$ in
such an orbit, the set of $\sigma$ satisfying $F(y)=\sigma y$ is a
coset of the stabilizer $G_y$. The orbit therefore contributes
$|Gy|\,|G_y|=|G|$.
\end{proof}

For a finite quotient of curves, its geometric fibers are the group
orbits. Consequently \eqref{eq:average} includes every ramified fiber.

\begin{proposition}\label{prop:rough}
There are an integer $e\ge1$ and a constant $B>0$ such that, for every
$n\ge1$,
\begin{equation}\label{eq:rough}
 \left|\#C(\FF_{q^{en}})-q^{en}-1\right|
 \le Bq^{en/2}.
\end{equation}
\end{proposition}

\begin{proof}
Choose a separating function $z\in\FF_q(C)$, and let $L$ be the Galois
closure of $\FF_q(C)/\FF_q(z)$. Let $k_0$ be the full constant field
of $L$, and let $D/k_0$ be the smooth projective curve with function
field $L$. Put
\[
 G=\Gal(L/k_0(z)),\qquad
 H=\Gal(L/k_0(C)).
\]
Then $D/G=\PP^1$ and $D/H=C_{k_0}$. Choose
$k_1=\FF_{q^e}\supseteq k_0$ so that $q^e$ is a square and
$q^e>(h+1)^4$, where $h=g(D)$. Since $L/k_0$ is regular, these
quotients and their groups are preserved by extension to $k_1$.

Fix $n\ge1$ and write $Q=q^{en}$ and $A=2h+1$. Every element of $G$
commutes with $\Frob_Q$. Equations~\eqref{eq:twisted-count} and
\eqref{eq:average}, applied to $G$ and $H$, give
\begin{equation}\label{eq:two-averages}
 T_\sigma(Q)\le Q+1+A\sqrt Q,\qquad
 \sum_{\sigma\in G}T_\sigma(Q)=|G|(Q+1),\qquad
 \sum_{\sigma\in H}T_\sigma(Q)=|H|\,\#C(\FF_Q).
\end{equation}
The sum over $H$ gives the upper bound. For the lower bound, subtract
the sum over $G\setminus H$ from the sum over $G$:
\[
 |H|\,\#C(\FF_Q)
 \ge |G|(Q+1)-(|G|-|H|)(Q+1+A\sqrt Q).
\]
With $d=[G:H]$ this yields
\begin{equation}\label{eq:two-sided}
 Q+1-(d-1)A\sqrt Q
 \le\#C(\FF_Q)\le Q+1+A\sqrt Q.
\end{equation}
Thus \eqref{eq:rough} holds with $B=A\max\{1,d-1\}$.
\end{proof}

\section{The e\~ne square and completion}

For $P(t)=\prod_i(1-\beta_i t)\in1+t\CC[t]$, let $\overline P$
denote coefficient conjugation. Then
\begin{equation}\label{eq:square}
 (P\ene\overline P)(t)
 =\prod_{i,j}(1-\beta_i\overline{\beta_j}t)
 =\exp\left(-\sum_{n\ge1}\frac{|w_n(P)|^2}{n}t^n\right).
\end{equation}
If $B\ge0$, $R>0$, and $|w_n(P)|\le B R^n$ for every $n$,
the exponential is holomorphic
and nonzero on $|t|<R^{-2}$. Each nonzero $\beta_i$ supplies the
diagonal factor $1-|\beta_i|^2t$, so
\begin{equation}\label{eq:spectral}
 |\beta_i|\le R.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take $e$ and $B$ from Proposition~\ref{prop:rough}, and apply
\eqref{eq:spectral} to $P_{C_e}$ with $R=q^{e/2}$. By
\eqref{eq:classical} and \eqref{eq:basechange},
\[
 |w_n(P_{C_e})|
 =\left|q^{en}+1-\#C(\FF_{q^{en}})\right|
 \le Bq^{en/2}.
\]
Hence $|\alpha_i^e|\le q^{e/2}$ and $|\alpha_i|\le\sqrt q$.
The product identity in \eqref{eq:classical} forces equality for
every $i$. The point bound follows from the power-sum identity there
and the triangle inequality.
\end{proof}


\begin{thebibliography}{9}

\bibitem{Almkvist}
G.~Almkvist,
\emph{The Grothendieck ring of the category of endomorphisms},
J.~Algebra \textbf{28} (1974), no.~3, 375--388.
\href{https://doi.org/10.1016/0021-8693(74)90047-7}{doi:10.1016/0021-8693(74)90047-7}.

\bibitem{BarskyPerezMarcoRamis}
D.~Barsky, R.~P\'erez-Marco, and J.-P.~Ramis,
\emph{A natural e\~ne product construction of the Big Witt ring},
arXiv:2606.01395v2, 2026.
\url{https://arxiv.org/abs/2606.01395v2}.

\bibitem{Bombieri}
E.~Bombieri,
\emph{Counting points on curves over finite fields
(d'apr\`es S.~A.~Stepanov)},
S\'eminaire Bourbaki, 1972/73, expos\'e~430,
Springer-Verlag, 1974, pp.~234--241.
\url{https://www.numdam.org/item/SB_1972-1973__15__234_0/}.

\bibitem{OortSchappacher}
F.~Oort and N.~Schappacher,
\emph{Early history of the Riemann Hypothesis in positive characteristic},
in \emph{The Legacy of Bernhard Riemann After One Hundred and Fifty Years},
Vol.~II, L.~Ji, F.~Oort, and S.-T.~Yau (eds.),
Advanced Lectures in Mathematics, vol.~35,
Higher Education Press and International Press,
Beijing--Boston, 2016, pp.~595--631.
\url{https://webspace.science.uu.nl/~oort0109/EigArt-HistpRH-2016.pdf}.

\bibitem{PerezMarco}
R.~P\'erez-Marco,
\emph{The e\~ne product over a commutative ring},
arXiv:1911.09140v2, 2026; first version 2019.
\url{https://arxiv.org/abs/1911.09140v2}.

\bibitem{Stichtenoth}
H.~Stichtenoth,
\emph{Algebraic Function Fields and Codes},
second edition, Graduate Texts in Mathematics, vol.~254,
Springer-Verlag, Berlin--Heidelberg, 2009.
\href{https://doi.org/10.1007/978-3-540-76878-4}{doi:10.1007/978-3-540-76878-4}.

\end{thebibliography}
\end{document}